\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[A sharp remainder for octagons]{A sharp remainder for the minimum convex\\ hull area of connected regular octagons}
\begin{abstract}
For $n$ regular octagons of apothem $1/2$ with disjoint
interiors and connected graph of shared whole sides, the
least area of the convex hull is
$(\sqrt2-1/2)n+\Theta(n^{2/3})$.
The same estimate holds for paths with no additional
contacts. The upper bound was obtained by a construction
using separated rows. For the lower bound we use the
triangulation estimate of Paper 079. On the dual tree
we contract edges whose deviations from the critical
stagger exceed a threshold. The algebraic cost of a
nonzero sum on a contracted face is paid entirely by
original exceptional faces. The regular triangles
contribute zero to this sum, even if many of them have
been contracted.
\end{abstract}
\maketitle

\section{The minimum}
Use the conventions of \cite[II.10]{K}. Let $H(n)$
be the least Euclidean area of the convex hull of $n$
regular octagons of apothem $1/2$, with disjoint interiors
and connected by common whole sides. Write $H_p(n)$
for the minimum when the cells must form a path with
all other pairs disjoint, even on their boundaries.
Set $D=\sqrt2-1/2$.

\begin{theorem}\label{main}
There exist positive absolute constants $a,b$ and $n_0$
such that for $n\ge n_0$
\[
    Dn+a n^{2/3}\le H(n)\le H_p(n)\le Dn+b n^{2/3}.
\]
\end{theorem}
The upper estimate is from \cite{Rows,Even}. In cell
units the linear coefficient is $(3+\sqrt2)/4$.
The point of the lower estimate is that no assumption
about rows, their lengths or the lengths of the paths
between them is required.

\section{Errors on a plane graph}
For a given animal let $P$ be the centre hull, $V$ the
cell hull area and $T=V-Dn+1$. We use \cite{Tri}, in
particular $1+\operatorname{diam}P+\sqrt n=O(T)$.
Fix a spanning tree of whole-side steps and the plane
graph of that theorem. Every other edge, called a cross
edge here, belongs to at least one of $2n-O(T)$ selected
triangles. Each selected triangle has a tree base from
$(0,0)$ to $(1,0)$ in local coordinates and apex
\[
           (1/2+u,D+v),\qquad |u|\le v\le0.001.
\]
The sum of $v$ is $O(T)$ and the other face boundaries
have $O(T)$ edge occurrences altogether. The axes in
each local description differ from the global ones by
octagonal symmetries.

Associate to an oriented cross edge of vector $w$ the
vector $w^0$ obtained by replacing the apex by $(1/2,D)$.
This does not depend on the incident selected triangle.
Indeed the possible ideal vectors are rotations by multiples
of $\pi/4$ of $(\pm1/2,D)$ and their negatives. Distinct
possibilities are separated by more than $0.01$.
For example the angle of $(1/2,D)$ lies strictly between
$60^\circ$ and $62^\circ$, and reflection and octagonal
rotation give separation of at least $11^\circ$.
The error has magnitude at most $0.001\sqrt2$.
For a tree edge put $w^0=w$. Write
\[
                       e(w)=w-w^0 .
\]
The error reverses under reversal of an edge. The sum of
its magnitudes over the graph is $O(T)$. No cross edge
has zero error. Indeed in local coordinates the horizontal
component of any whole-side walk is in
$\mathbb Z+(\sqrt2/2)\mathbb Z$, which excludes $\pm1/2$.
The tree connects every pair of sites.

For an oriented boundary walk around a face $F$, keeping
the face on the left, put
\[
                q(F)=\sum_{\partial F} e(w)
                    =-\sum_{\partial F}w^0 .
\]
Include the unbounded face and count bridges twice in
opposite directions. Every selected triangle has $q=0$,
since its ideal triangle closes.

\section{Contraction and the algebraic estimate}
The plane dual edges corresponding to the cross edges
form a tree on the faces. Indeed deleting all cross edges
leaves the spanning tree with a single face, so the dual
edges connect all faces, and their number is one less than
the face count by Euler's formula.

Choose a threshold $h>0$. Delete all cross edges with
$|e|>h$, contracting the corresponding edges of the dual
tree. At most $O(T/h)$ edges disappear. Let $F$ denote
a current face, and let $m(F)$ count the original boundary
occurrences of the \emph{nonselected} faces merged into
it, with no contribution from selected triangles.
Then
\begin{equation}\label{cost}
 \sum_F m(F)=O(T),\qquad
 q(F)=\sum_{G\text{ merged into }F}q(G).
\end{equation}
The second identity follows by cancelling opposite
traversals of deleted edges. It is important here that
we can use the original exceptional boundaries even for
a merged face with a very long current boundary.

\begin{lemma}\label{charged}
The number of current faces of dual degree at most two
and with $q(F)\ne0$ is $O(hT)$.
\end{lemma}
\begin{proof}
Such a face satisfies $|q(F)|\le2h$. Its coordinates are
sums of at most $m(F)$ signed ideal components by
\eqref{cost}. All ideal components belong to a fixed
finite subset of $\mathbb Q(\sqrt2)$, including the
components of the tree steps. For a nonzero coordinate
multiply by a fixed common denominator to obtain
$a+b\sqrt2$ with integral $a,b$. Its absolute value is
$O(h)$ and its conjugate has absolute value $O(m(F))$.
Their product is a nonzero integer. Thus
$1\le C h m(F)$ for an absolute constant $C$. Sum
using \eqref{cost}.
\end{proof}

Every dual leaf has nonzero $q$, since its unique surviving
cross edge has nonzero error. A tree with at least two
vertices has at most as many vertices of degree at least
three as leaves. Thus the number of vertices other than
degree-two vertices with $q=0$ is $O(1+hT)$. The same
bound holds for the number of maximal chains through
those degree-two vertices by suppressing them in the
tree. This convention also covers a one-vertex tree.

\section{Length along a chain}
Orient such a chain and orient each crossed primal edge
so that the walk passes from its left face to its right
face. The incoming and outgoing errors are then identical
at every internal face by $q=0$. Write $e$ for this fixed
nonzero vector and $a$ for the unit vector obtained by
rotating $e/|e|$ clockwise through a right angle.

\begin{lemma}\label{step}
At each internal face that is an original selected
triangle, the displacement from the incoming edge midpoint
to the outgoing edge midpoint has projection on $a$
at least $1/(2\sqrt2)$.
\end{lemma}
\begin{proof}
Choose positively oriented coordinates with the base
horizontal and the apex above it. When moving from the
left side to the right side both crossed vectors point
from a base endpoint towards the apex. Their common
error is $(u,v)$, and the midpoint displacement is
$(1/2,0)$. Its projection is
$v/(2\sqrt{u^2+v^2})\ge1/(2\sqrt2)$.
Reversing the passage reverses both vectors in the
projection.
\end{proof}

All current faces other than surviving selected triangles
have combined boundary length $O(T+T/h)$. Indeed the
original exceptional boundaries have length $O(T)$ as
edge lengths are bounded. At most twice the number of
deleted edges in selected triangles can have been touched,
and the boundary of each merged face consists of parts
of its original boundaries. Consequently the sum of
the absolute midpoint displacements at all exceptional
internal faces is $O(T+T/h)$, since each such displacement
is bounded by the length of its face walk.

The projections along each chain telescope to at most
$\operatorname{diam}P=O(T)$. Sum the preceding lemma over
the chains, allowing the total exceptional displacement
as an error. An original surviving selected triangle is
always an internal degree-two vertex with $q=0$.
Counting also the lost triangles gives
\[
                   n=O\big(T(1+hT)+T+T/h\big).
\]
Take $h=T^{-1/2}$ to obtain $n=O(T^{3/2})$.
This proves Theorem~\ref{main}.

The file \texttt{Item21OctDual.lean} checks arithmetic,
projection, tree counts, cancellation and scale estimates.
The plane dual argument, the geometric input from
\cite{Tri} and the full theorem are written proofs.


\begin{thebibliography}{9}
\bibitem{Rows} P. Gaur, The minimum convex hull of a connected
arrangement of regular octagons, manuscript (2026), Paper 033.
\bibitem{Even} P. Gaur, The leading term for minimum convex hulls
of animals of even regular polygons, manuscript (2026), Paper 041.
\bibitem{Tri} P. Gaur, A triangulation estimate for nearly dense
connected arrangements of regular octagons, manuscript (2026), Paper 079.
\bibitem{K}  Polyominoes with maximum convex hull:
a diploma thesis and beyond, \href{https://arxiv.org/abs/2612.18485}{arXiv:2612.18485} (2026).
\end{thebibliography}
\end{document}